\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{hyperref}
\definecolor{link}{rgb}{0,.30,.34}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={Coarse nonembeddability of Lp into ell p for p greater than 2},
 pdfkeywords={coarse embeddings, Banach spaces, metric geometry}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}

\newcommand{\E}{\mathbb E}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Coarse nonembeddability of $L_p$ into $\ell_p$ for $p>2$\par}
\medskip
27 December 2026
\end{center}

\begin{abstract}
We prove that $L_p[0,1]$ does not coarsely embed into $\ell_p$ for
$2<p<\infty$, answering Problem 24 of Baudier and Lancien.
More generally, let $1\le r<p$ and $p>2$. For every bornologous
map from $\ell_p(\ell_r)$ to $\ell_p$, the infimum of the image
distances at any prescribed positive distance is at most twice the
limiting oscillation at zero. The proof combines a simultaneous
radius estimate for maps on increasing tuples with an inequality
for averages on opposite faces of a discrete grid. A choice of
labels according to the signs of the grid coordinates allows the
two estimates to be applied at fixed distances.
\end{abstract}

\noindent\small\textit{Mathematics Subject Classification (2020).}
46B85, 51F30.\\
\textit{Keywords.} Coarse embeddings, Banach spaces, discrete grids, concentration.
\normalsize

\section{Introduction}

Can a map $F:L_p[0,1]\to\ell_p$ keep bounded distances bounded
while sending all sufficiently distant pairs arbitrarily far apart?
For $p>2$ we show that at every scale some pairs have image distance
bounded by the same constant. The obstruction already occurs on
a subspace formed by disjointly supported copies of Hilbert space.

For a map $F$ between normed spaces put
\[
 \omega_F(s)=\sup_{\|x-y\|\le s}\|F(x)-F(y)\|,\qquad
 \sigma_F(R)=\inf_{\|x-y\|=R}\|F(x)-F(y)\|.
\]
The map is \emph{bornologous} if $\omega_F(s)<\infty$ for all $s>0$.
It is a \emph{coarse embedding} if in addition
$\inf_{R\ge t}\sigma_F(R)\to\infty$ as $t\to\infty$.
We work over the reals and write $\ell_p(\ell_r)$ for the space of
sequences $x=(x_i)$ in $\ell_r$ with
$\|x\|=(\sum_i\|x_i\|_r^p)^{1/p}<\infty$.

\begin{theorem}\label{main}
Let $2<p<\infty$ and $1\le r<p$. Every bornologous map
$F:\ell_p(\ell_r)\to\ell_p$ satisfies
\begin{equation}\label{bound}
              \sigma_F(R)\le 2\inf_{s>0}\omega_F(s)
                       \qquad (R>0).
\end{equation}
\end{theorem}

In particular, a uniformly continuous $F$ has $\sigma_F(R)=0$
for every $R>0$. For the coarse problem the right side of
\eqref{bound} can be positive. Its independence of $R$ is decisive.

\begin{corollary}\label{Lp}
For $2<p<\infty$, every bornologous map $L_p[0,1]\to\ell_p$
satisfies \eqref{bound}. In particular $L_p[0,1]$ does not coarsely
embed into $\ell_p$.
\end{corollary}

\begin{proof}
Choose pairwise disjoint intervals $A_i\subset[0,1]$ of positive length.
On each $A_i$ with normalized Lebesgue measure take independent standard
Gaussian variables $(\gamma_{ij})_j$. If $\gamma$ is standard normal,
define, initially for finite arrays,
\[
 (Tx)|_{A_i}=\frac{\sum_j x_{ij}\gamma_{ij}}
                    {(|A_i|\E|\gamma|^p)^{1/p}}
\]
and set $Tx=0$ elsewhere. The integral of $|Tx|^p$ over $A_i$ equals
$(\sum_j|x_{ij}|^2)^{p/2}$ by the Gaussian sum law. Thus $T$ extends
to an isometry of $\ell_p(\ell_2)$ into $L_p[0,1]$.
Apply Theorem~\ref{main} with $r=2$ to $F\circ T$, observing that
$\sigma_F\le\sigma_{F\circ T}$ and $\omega_{F\circ T}\le\omega_F$.
\end{proof}

The coarse nonembedding holds over the complex field as well. Restrict
to the real subspace in the domain and split real and imaginary parts
in the target. This last operation is a real linear isomorphism onto
a real $\ell_p$ space.

\subsection*{Background and strategy}

Corollary~\ref{Lp} answers the question posed in
\cite[Problem~24, p.~222]{BL}. Kalton and Randrianarivony
\cite[Theorem~5.5]{KR} excluded coarse-Lipschitz embeddings of
$\ell_p(\ell_2)$ into $\ell_2\oplus\ell_p$ for $p>2$.
Their conclusion concerns maps with a linear lower bound at large
distances. The compression bound in \cite[Section~9.7]{BL} still
allows slow divergence. For equivariant maps, \'Swi\k{e}cicki
\cite[Corollary~16]{S} obtained a nonembedding result using affine
isometric actions. Here the map may be discontinuous and has no
symmetry assumptions.

The proof has two estimates. The first uses successive coordinate
intervals in $\ell_p$, in the spirit of the concentration argument
of \cite[Theorem~4.2]{KR}. It groups the labels of an increasing tuple
so that changing a whole group has bounded cost. The second compares
long and short displacements on grids, a theme of metric cotype
\cite{MN}. We apply the Mazur map from $\ell_p$ to $\ell_2$
(cf.~\cite[p.~312]{BL}) to \emph{face averages}. Two adjacent cells
then give exactly the same vector on their common face.

To see the role of the exponents, consider $p=4$ and $r=2$.
We use $k^4$ coordinates of a grid, each controlling one Hilbert
summand, and $k^2$ groups of labels. The first estimate yields
a radius of order $k^{1/2}$ after subtraction of a reference value.
The second then bounds the sum of the fourth powers of the opposite
face displacements by $O(k^3)$. If a fixed distance in the source
were sufficiently well separated, each of the $k^4$ directions
would contribute a fixed positive amount.

\section{Choosing labels simultaneously}\label{labels}

Write $[\N]^d$ for the increasing $d$-tuples of positive integers.
For $d=mN$ write a tuple as $m$ consecutive groups of $N$ labels.
We allow any change within one group that leaves the tuple increasing.

\begin{lemma}\label{radius}
Let $1\le p<\infty$ and let $\mathcal F$ be a finite family of
bounded maps $f:[\N]^{mN}\to\ell_p$. Suppose
\[
       \|f(n)-f(n')\|_p\le W
\]
whenever $n,n'$ agree outside one group, for every $f\in\mathcal F$.
For every $\eta>0$ there are integers
\[
 n_1^-<n_1^+<n_2^-<n_2^+<\cdots<n_{mN}^-<n_{mN}^+
\]
and centers $c_f\in\ell_p$ such that for all sign choices
$\theta\in\{-,+\}^{mN}$ and all $f\in\mathcal F$,
\[
 \big\| f(n_1^{\theta_1},\ldots,n_{mN}^{\theta_{mN}})-c_f\big\|_p
       \le m^{1/p}W+\eta .
\]
\end{lemma}

The radius depends on the number of groups. The number of labels in a
group and the size of the family affect only how far one must go to
select the labels.

\begin{proof}
For each $f$ define $h_f(P)$ on prefixes of lengths $0,\ldots,mN$.
At full length set $h_f=f$. Proceeding downwards in length, choose
at each depth an infinite sequence of labels along which
\[
              h_f(P,n)\longrightarrow h_f(P)
                    \quad\text{coordinatewise}
\]
for every parent $P$ of that length and every $f$. This is possible by
diagonal selection over the countably many prefixes and coordinates.
Only labels beyond $P$ are used. The limits belong to $\ell_p$ with
the same bound as $f$, as is seen by restricting to finite sets of
coordinates. Put $c_f=h_f(\varnothing)$.

Suppress the subscript $f$. If $P$ ends at a group boundary and $A,B$
are two possible next groups, compare $f(P,A,T)$ and $f(P,B,T)$
with the same suffix $T$ beyond both groups. Pass to the selected
limits in $T$, last label first. Lower semicontinuity of the norm gives
$\|h(P,A)-h(P,B)\|_p\le W$. Now keep $A$ fixed and pass to the limits
in $B$, again last label first. We obtain
\begin{equation}\label{inc}
                     \|h(P,A)-h(P)\|_p\le W .
\end{equation}
In particular we pay for a group only once.

Let $P_q$ be the projection onto the first $q$ target coordinates.
Put $\delta=\eta/(3m)$ and choose $q_0$ so that all the centers
have tails of norm at most $\delta$ after $q_0$.
Suppose the first $j-1$ groups have been selected and all corresponding
prefix values have tails of norm at most $\delta$ after $q_{j-1}$.
For each of the next $N$ positions choose two successive new labels
from the sequence for that depth, beyond all earlier labels, so that
\[
       \|P_{q_{j-1}}(h_f(P,n)-h_f(P))\|_p\le\delta/N
\]
for either label $n$, all earlier choices $P$ and all maps $f$.
There are only finitely many conditions at every step.
Keep the cut fixed throughout the group. Once it is complete, choose
$q_j>q_{j-1}$ so that all resulting prefix values have tails of norm
at most $\delta$ after $q_j$.

Along any selected tuple let $u_j$ be the increment in \eqref{inc}
for group $j$. Its first $q_{j-1}$ coordinates have norm at most
$\delta$ by telescoping, and its tail after $q_j$ has norm at most
$2\delta$. Thus $u_j$ is within $3\delta$ of its restriction to
$(q_{j-1},q_j]$. These intervals are disjoint, so
\[
  \|f(n)-c_f\|_p
  =\Big\|\sum_{j=1}^m u_j\Big\|_p
  \le \Big(\sum_{j=1}^m\|u_j\|_p^p\Big)^{1/p}+3m\delta
  \le m^{1/p}W+\eta .\qedhere
\]
\end{proof}

\section{An inequality for opposite faces}\label{faces}

Let $H,N$ be positive integers. The grid $V=\{0,\ldots,H\}^N$
has unit cells with corners $t+\{0,1\}^N$, where
$t\in C=\{0,\ldots,H-1\}^N$. Fix a direction $i$ and write
$t_{-i}$ for the other $N-1$ coordinates of $t$.
For $0\le j\le H$ and $g:V\to\ell_p$ define
\[
 U_i^j(t_{-i})=\E_{\varepsilon_{-i}}g(v),\qquad
 v_i=j,\quad v_l=t_l+\varepsilon_l\quad(l\ne i),
\]
where the $\varepsilon_l$ are independent uniform bits.
These are averages over the successive faces along a column of $H$ cells.

\begin{lemma}\label{grid}
Let $2<p<\infty$. Suppose $\|g(v)\|_p\le B$ on $V$ and the
images of the corners of each unit cell have diameter at most $D$.
Then
\begin{equation}\label{energy}
 \sum_{i=1}^N\E_{t_{-i}}\|U_i^H(t_{-i})-U_i^0(t_{-i})\|_p^p
 \le p^2 2^{2p-4} H^2 B^{p-2}D^2 ,
\end{equation}
with uniform averages over the transverse indices.
\end{lemma}

\begin{proof}
Fix $t\in C$ and let $Y=g(t+\varepsilon)$ for a uniform random corner.
Set $M=\E Y$ and $d_i=\E[(2\varepsilon_i-1)Y]$. The two face
averages perpendicular to direction $i$ are $M-d_i$ and $M+d_i$.
For each target coordinate $a$ let $S_a=(\sum_i |d_{i,a}|^2)^{1/2}$.
The $N$ signs $2\varepsilon_i-1$ are orthonormal and have mean zero.
For any $c\in\ell_p$, Bessel's inequality and Jensen's inequality give
\[
 S_a^2\le\E |Y_a-c_a|^2,\qquad
 \|S\|_p^p\le\E\|Y-c\|_p^p .
\]
Taking first $c=0$ and then $c=g(t)$ yields $\|S\|_p\le\min(B,D)$.

Apply $J(x)=\sgn(x)|x|^{p/2}$ coordinatewise. On the interval between
$M_a-d_{i,a}$ and $M_a+d_{i,a}$, the derivative of $J$ is at most
$(p/2)(|M_a|+S_a)^{p/2-1}$. Hence by H\"older's inequality,
\begin{align}
 \sum_i\|J(M+d_i)-J(M-d_i)\|_2^2
 &\le p^2\sum_a (|M_a|+S_a)^{p-2}S_a^2 \notag\\
 &\le p^2(\|M\|_p+\|S\|_p)^{p-2}\|S\|_p^2
 \le p^2(2B)^{p-2}D^2 .\label{cell}
\end{align}

For scalars $x,y$ we have $|x-y|^p\le2^{p-2}|J(x)-J(y)|^2$.
For equal signs this follows from superadditivity of the $p/2$ power
on $[0,\infty)$, and for opposite signs from convexity.
At fixed $i,t_{-i}$, consecutive cells have exactly the same mean
on their shared face. Telescoping in $\ell_2$ and using Cauchy--Schwarz,
\[
 \|U_i^H-U_i^0\|_p^p
 \le 2^{p-2}H\sum_{j=0}^{H-1}
              \|J(U_i^{j+1})-J(U_i^j)\|_2^2 .
\]
Averaging over $t_{-i}$ turns the sum over $j$ into $H$ times the
uniform cell average. Sum over $i$ and apply \eqref{cell}.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{proof}

Fix $R,s>0$. Write $W=\omega_F(R)$ and $D=\omega_F(s)$.
Suppose that $\gamma=\sigma_F(R)-2D>0$. Keep these quantities fixed.
For an integer $k\ge2$ let
\[
 N=\lfloor k^p\rfloor,\qquad m=\lceil k^r\rceil,\qquad
 \lambda=2^{-1/r}R,\qquad L=\lceil\lambda k/s\rceil .
\]
We arrange the labels in an $m$ by $N$ array.
Each row is a group for Lemma~\ref{radius}. Each column corresponds to
one $\ell_r$ summand of the source.

\subsection*{Selecting a bounded image at every amplitude}

For $a\in\{0,\ldots,L\}^N$ and an increasing tuple
$n=(n_{ji})_{j\le m,\,i\le N}$ in row order, put
\[
 x(a,n)_i=\frac{\lambda a_i}{L m^{1/r}}
                 \sum_{j=1}^m e_{n_{ji}}\quad (i\le N),\qquad
 x(a,n)_i=0\quad(i>N),
\]
where $(e_l)$ is the unit vector basis of $\ell_r$.
Each nonzero column has norm $\lambda a_i/L$. In particular
$\|x(a,n)\|\le\lambda N^{1/p}$, and for fixed $k$ the maps
$f_a(n)=F(x(a,n))$ are bounded by bornology.

Replacing one row changes each column by at most $R/m^{1/r}$,
so the total change in the source is at most
$RN^{1/p}/m^{1/r}\le R$. Lemma~\ref{radius} with $\eta=1$
therefore gives two labels $n_{ji}^-,n_{ji}^+$ at every position
simultaneously for all $a$. For each fixed $a$, the resulting
values of $f_a$ lie in a ball of radius $m^{1/p}W+1$.

\subsection*{Changing signs}

Let $v\in\{-L,\ldots,L\}^N$. Use the positive labels throughout
column $i$ when $v_i\ge0$ and the negative labels otherwise.
Denote the resulting tuple by $n(v)$, put $|v|=(|v_i|)_i$, and set
\[
       y(v)=F(x(|v|,n(v))),\qquad
       g(v)=y(v)-y(|v|).
\]
The center from Lemma~\ref{radius} can vary with the amplitude.
Both terms have exactly the same amplitude, so
\begin{equation}\label{size}
                  \|g(v)\|_p\le 2(m^{1/p}W+1).
\end{equation}
The reference value $y(|v|)$ will also cancel on opposite faces.

Consider two vertices of a unit cell. In a column where the choice
of labels changes, one of the two amplitudes is zero. Whether or
not the choice changes, the column displacement is at most $\lambda/L$.
Thus the source diameter on this cell is at most
$\lambda N^{1/p}/L\le s$. The same estimate holds for the all-positive
choice. Consequently $y$ has cell diameter at most $D$ and $g$ has
cell diameter at most $2D$.

Now compare corresponding vertices of two opposite outer faces
perpendicular to direction $i$. In the $i$th column the source
vectors for $y$ have disjoint supports and norm $\lambda$.
All other columns agree. The distance is exactly $2^{1/r}\lambda=R$.
In any column of cells in direction $i$, choose a corresponding
pair of corners on its two end faces. Each end-face mean of $y$
is within $D$ of the chosen value on that face. The difference of
these two means thus has norm at least $\sigma_F(R)-2D=\gamma$.
The subtracted values $y(|v|)$ agree pointwise across these faces,
so the very same lower bound holds for $g$.

\subsection*{The exponent gap}

Translate the grid to $\{0,\ldots,2L\}^N$. By Lemma~\ref{grid}
and \eqref{size},
\[
 N\gamma^p\le p^2 2^{2p-4}(2L)^2
             \big[2(m^{1/p}W+1)\big]^{p-2}(2D)^2 .
\]
As $k$ grows, the left side has order $k^p$ and the right side is
$O(k^{2+r(p-2)/p})$. This is impossible since
\[
             p-\left(2+\frac{r(p-2)}p\right)
                    =(p-2)\left(1-\frac rp\right)>0 .
\]
Hence $\sigma_F(R)\le2\omega_F(s)$ for all $R,s>0$, proving \eqref{bound}. \hfill$\square$

\paragraph{The endpoints.}
When $r=p$, reindexing gives an isometry $\ell_p(\ell_p)\cong\ell_p$.
When $p=r=2$, the same is true of $L_2[0,1]$ and $\ell_2$.
The strict exponent gap is consistent with both examples.

\paragraph{AI contribution statement.}
A human contributor selected the problem and directed the investigation.
OpenAI ChatGPT and Codex developed the mathematical arguments and
wrote the manuscript. A separate AI agent reviewed two working proofs
of the Hilbert-summand case and checked the mixed-space extension
in the first draft. The present exposition combines the signed grid
of the second proof with that extension. No independent human
verification or formal proof is claimed.

\end{document}